\documentclass[11pt]{article}
\usepackage[margin=1.08in,letterpaper]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Geodesic samples in the asymptotic spectrum of tensors},pdfauthor={Zhongpai Gao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\G}{\mathcal G}
\newcommand{\R}{\mathbb R}
\newcommand{\cat}{\mathrm{CAT}(0)}
\newcommand{\cross}[1]{X_{#1}}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\arcosh}{arcosh}
\DeclareMathOperator{\diam}{diam}
\newcommand{\F}{\mathbb F}
\allowdisplaybreaks
\title{\bfseries Geodesic samples in the asymptotic\\ spectrum of tensors}
\author{Zhongpai Gao}
\date{}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{circlemultiplydisplay}{2A02}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{vextendsingle}{20D3}
\renewcommand{\S}{\ensuremath{\mathsection}}
\begin{document}
\maketitle
\begin{abstract}
Fix linearly independent geodesic directions at a point of a smooth Riemannian manifold. If the sectional curvature is negative on each plane they span in pairs, every fixed finite pattern of signed radial samples, shrunk sufficiently far towards the centre, admits one tensor spectral point giving all its distances over any field. We embed the samples isometrically in a Euclidean product of tripods and lines, then apply the tensor price theorems of OpenAI. The embedding uses the mixed fourth derivative of squared distance. For two rays we determine the sharp asymptotic range of radii for which every finite sample embeds in such a product. On a Hadamard manifold, even with zero sectional curvatures, one axis may carry arbitrary samples if the remaining rays carry at most one mark each. A seven-point example separates these constructions from gluing Euclidean pieces at points. A second seven-point example at a smooth flat centre obstructs even products of real trees. For real analytic Hadamard manifolds the fixed-pattern result holds without strict negativity.
\end{abstract}

\section{Distances on geodesics}

Draw two perpendicular geodesics in the hyperbolic plane. Mark the centre, the four points at distance $r$ from it and two more points at distance $2r$, one on each positive ray. A single tensor invariant can assign all twenty-one pairs their exact distances for small $r$. Gluing Euclidean pieces at points fails for these seven marks at every $r>0$. A tripod factor lets two projected rays share a segment before separating.

Fix a field $k$ and a finite set of labels $S$. A tensor has one finite-dimensional space at each label. A restriction applies a linear map at each label. A spectral point $\phi$ has nonnegative real values, takes zero and the scalar unit to zero and one, is monotone under restriction, adds on full direct sums and multiplies on tensor products grouped by label \cite{Str,WZ}. A binary wire $E_{ij}$ is $e_0\otimes e_0+e_1\otimes e_1$ at $i,j$, with unit factors elsewhere. A positive-diameter table is \emph{spectral over $k$} if for one spectral point and one scale $w>0$,
\begin{equation}\label{scale}
                     d_{ij}=w\log_2\phi(E_{ij}) \qquad(i\ne j).
\end{equation}
A \emph{tripod} consists of three half-lines joined at their origins. All products of metric spaces below use the Euclidean product distance, so squares of distances add.

Let $u_1,\ldots,u_m$ be linearly independent unit vectors at $o$ in a smooth Riemannian manifold. Work in a convex normal neighbourhood. On axis $i$ write $\gamma_{i,\sigma}(x)=\exp_o(\sigma x u_i)$ for $x\ge0$ and $\sigma=\pm1$. A sample consists of $o$ and one or more marks on these rays. Either sign can be omitted. Let $K_{ij}$ be the sectional curvature at $o$ of the plane spanned by $u_i,u_j$, positive on a sphere.

\begin{theorem}[Several radii on every ray]\label{radial}
Suppose $K_{ij}<0$ for every $i\ne j$. For any fixed finite sets of positive numbers $A_{i,\sigma}$, the sample at radii $r A_{i,\sigma}$ embeds isometrically in a finite product of tripods and lines for all sufficiently small $r>0$. In particular it is spectral over every field.

More precisely, there are constants $R_0,c_0>0$ depending only on the local geometry and the chosen directions such that the same conclusions hold for \emph{every} finite sample at radii in $[\epsilon,R]$ whenever
\begin{equation}\label{annulus}
  0<\epsilon\le R\le R_0,\qquad
                   R^2\big(1+\log(R/\epsilon)\big)\le c_0 .
\end{equation}
Here and below $\log$ without a subscript is natural.
\end{theorem}

\begin{theorem}[One freely sampled axis]\label{free}
On a smooth Hadamard manifold there is $R_0>0$ such that the same embedding and spectral conclusions hold for arbitrary finite samples in $(0,R_0]$ on both rays of one axis, with at most one mark on each remaining signed ray. Sectional curvatures may vanish. In particular, a single radius on each signed ray may be chosen independently, with no lower bound or ratio constraint.
\end{theorem}

Theorem~\ref{zeroplane} gives a smooth counterexample to the fixed-pattern product assertion when curvature vanishes at the centre. Theorem~\ref{analyticmain} proves the assertion for all real analytic Hadamard manifolds. In each positive result the product may depend on the sample. For two rays, even allowing arbitrary real trees in the product, the logarithm in \eqref{annulus} has an exact leading constant.

\begin{theorem}[Two rays]\label{sharp}
Fix two rays making angle $0<\theta<\pi$ in a plane of sectional curvature $K<0$ at the centre. For small $R>0$ put
\[
 L(R)=\sup\big\{R^2\log(R/\epsilon):\,0<\epsilon\le R,\
                             \mathcal P(\epsilon,R)\big\},
\]
where $\mathcal P(\epsilon,R)$ means that every finite sample on the two rays at radii in $[\epsilon,R]$, together with the centre, embeds isometrically in some finite product of real trees and Euclidean spaces. Then
\[
                 \lim_{R\downarrow0} L(R)=\frac{6}{(-K)(1+|\cos\theta|)} .
\]
The lower bound uses only tripods and lines.
\end{theorem}

The upper bound concerns isometric embeddings in the stated products. It gives no obstruction to other spectral realizations. For example, even in an arbitrarily small negatively curved neighbourhood some finite two-ray samples fall outside this class of products. We do not know if all such samples are spectral.

\subsection{Which product theorem is used}

The following is a direct consequence of prior work. We explain the change of field since the geometric and local prices in the sources have different coefficient fields.

\begin{proposition}[OpenAI, product prices]\label{prices}
Every positive-diameter finite subset of a finite product of tripods and lines is spectral over every field.
\end{proposition}
\begin{proof}
The product is a subspace of the enlarged space of \cite[\S3]{ATC}. Take the extension supplied by \cite[Theorem~2.2]{ATC} and its geometric price $J=H_*$ over $\overline{\mathbb Q}$ from \cite[Theorem~3.1]{ATC}. Every pair lies in an apartment, obtained by choosing two rays in each tripod. Consequently $J(E_{ij})=d_{ij}\log 2$. For $S$ the full finite set put
\[
 I_2(S)=\sum_{\nu=0}^1\bigotimes_{i\in S} e_\nu,\qquad
 w=J(I_2(S))/\log 2.
\]
A full diagonal restricts to any wire, so $w\ge\diam S>0$. The direct sum rule gives
\[
 \exp\big(J(T\oplus_S U)/w\big)=\exp\big(J(T)/w\big)+\exp\big(J(U)/w\big).
\]
Together with the product and restriction rules this makes $\phi(T)=\exp(J(T)/w)$ a spectral point, with $\phi(0)=0$. Trivial legs leave the price unchanged, giving \eqref{scale} on the full set.

For a prime $p$ take a local sample over $\mathbb C_p$ at scale one by \cite[Corollary~3.5]{ATC}, using the number field $\mathbb Q$. By \cite[Lemma~3.6 and its proof]{ATC}, the residue price over $\overline{\F}_p$ is geometric and is given on an integral lift $T$ by
\[
                 J_{\rm res}(\overline T,x)
                     =\lim_{t\downarrow0} t^{-1}P_1(T,tx).
\]
On a binary wire the standard lift has local price $t d_{ij}\log2$ by the apartment rule. The limit therefore has the required wire prices, and the preceding normalization applies. Finally restrict coefficients to the prime field. By the field comparison lemma \cite[Lemma~2.3]{OAI}, a family of tensors over that field has the same attainable joint spectral values over any extension. Apply this to all wires together.
\end{proof}

The earlier theorem \cite[Theorem~3.43]{Stars} treats products of finite stars. Two rays give a line and three give a tripod. Our use of the later formulation fixes the residue-field and logarithm conventions. The product theorems supply a single price on configurations using all three rays. Combining individual spectral points by taking a Euclidean norm of their log values would give no general product rule.

\paragraph{Compatibility.}
Whenever every finite subset of a given set is spectral over $k$, one can choose compatible scaled prices on all its finite subsets. Indeed the possible pairs $(w,\phi)$ on a finite set of distinct sites of positive diameter form a compact set for pointwise convergence. Spectral values are bounded by tensor rank, the axioms are closed, and
\[
              \diam S\le w\le \sum_{ij\in T}d_{ij}
\]
for a spanning tree $T$. The upper bound follows by equating incident bits at each vertex to obtain the full diagonal. Restriction to a subset with the scale given by its own diagonal preserves scaled prices by \cite[\S2, normalization on subsets]{OAI}. In the product of the compact sets, equality of scaled evaluations after adjoining unit legs is closed. Every finite list of these conditions holds by taking a price on the union and restricting. Compactness gives the assertion, with zero price for nonzero tensors at a singleton. Thus \eqref{annulus} gives compatible prices throughout the indicated intervals, and Theorem~\ref{free} does so along the freely sampled axis with the other marks fixed. This argument makes no assertion about a whole neighbourhood of $o$.

\section{How one tripod changes squared distance}\label{blocks}

Let $e_i$ denote the coordinate vectors of $\R^m$ and let $G=(\langle u_i,u_j\rangle)$ be the positive definite Gram matrix. Represent a sample point $\gamma_{i,\sigma}(x)$ by its parameter vector $z=\sigma x e_i$ and the centre by $0$. The tangent model has squared distances $(z-z')^{\mathsf T}G(z-z')$. For a pair of signed rays $p=(i,\sigma)$ and $q=(j,\tau)$ on different axes write
\begin{equation}\label{excess}
 F_{pq}(x,y)=\dd(\gamma_{i,\sigma}(x),\gamma_{j,\tau}(y))^2
                        -x^2-y^2+2\sigma\tau G_{ij}xy .
\end{equation}
An unordered pair is given one order throughout. We write $t_+=\max(t,0)$.

\begin{lemma}[One pair of rays]\label{hinge}
On a finite sample suppose each $F_{pq}$ is a finite sum of terms
\begin{equation}\label{term}
                         \lambda(x-a)_+(y-b)_+,\qquad \lambda>0,
\end{equation}
where $a,b>0$ or $a=b=0$. For each term choose $u,v>0$ with
\[
 4uv=\lambda,\qquad ua=vb=h,\qquad
 w=\sigma u e_i+\tau v e_j .
\]
For $a,b>0$ this means $u^2=\lambda b/(4a)$ and $v^2=\lambda a/(4b)$. At $a=b=0$ one may choose the ratio $u/v$. If the sum over all terms satisfies
\begin{equation}\label{gram}
                        M:=\sum ww^{\mathsf T}\ \preceq\ G
\end{equation}
in the positive semidefinite order, the sample embeds isometrically in a finite product of tripods and lines.
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.04,line cap=round,thick]
\draw[black!55] (-2,0)--(0,0);
\draw[teal!80!black] (0,0)--(2.1,0)--(4,1);
\draw[orange!85!black] (2.1,0)--(4,-1);
\fill (0,0) circle (1.7pt) node[above] {$o'$};
\fill (2.1,0) circle (1.7pt);
\fill (4,1) circle (1.7pt) node[right] {$p(x)$};
\fill (4,-1) circle (1.7pt) node[right] {$q(y)$};
\node[below] at (-1,0) {opposite rays};
\node[below] at (1.05,0) {$h$};
\node[above,rotate=27.8] at (3.05,.5) {$ux-h$};
\node[below,rotate=-27.8] at (3.05,-.5) {$vy-h$};
\draw[black!30] (5.6,-1.22)--(5.6,1.22);
\begin{scope}[shift={(6.35,-.9)}]
\draw[->,black!60] (0,0)--(3.25,0) node[right] {$x$};
\draw[->,black!60] (0,0)--(0,2.06);
\draw[teal!80!black] (0,0)--(1.08,0)--(2.96,1.58);
\node[below] at (1.08,0) {$a$};
\node at (1.07,1.5) {$(x-a)_+$};
\end{scope}
\end{tikzpicture}
\caption{The projected centre $o'$ can be away from the vertex. Both marked rays follow the same segment of length $h$ before separating. Their speeds determine different radial thresholds $a=h/u$ and $b=h/v$.}
\label{fork}
\end{figure}

\begin{proof}
Use one tripod per term. Put its projected centre $o'$ at distance $h$ from the vertex on the incoming ray. From $o'$ follow the segment to the vertex at speed $u$ on $p$ and $v$ on $q$, then use different outgoing rays. The two opposite rays go backwards from $o'$ with the corresponding speeds, and all other axes stay at $o'$. Before both marks pass the vertex their distance is $|ux-vy|$. Afterwards it is $ux+vy-2h$. The change in its square is
\[
              (ux+vy-2h)^2-(ux-vy)^2=4(ux-h)(vy-h).
\]
Thus squared distances in this factor equal $(w^{\mathsf T}(z-z'))^2$ plus \eqref{term} on $p,q$ only. This includes $h=0$. The positive semidefinite matrix $G-M$ is the Gram matrix of vectors in a Euclidean space. Map each $z$ linearly there using those vectors as columns. Summing all squared distances gives \eqref{excess} with the correct tangent part restored, and the exact radial distances on each axis.
\end{proof}

One may adjoin a line with coefficient vector $\sigma u e_i-\tau v e_j$ to a tripod. The two contributions to $M$ then sum to a diagonal matrix. Keeping just the tripod gives a sharper estimate in Theorem~\ref{sharp}.

\paragraph{From an integral to a finite product.}
We will use a positive finite measure of terms instead of a finite sum. For a unit coefficient let
\begin{equation}\label{matrix}
 B_{pq}(a,b)=\frac14
 \begin{pmatrix} b/a & \sigma\tau\\ \sigma\tau & a/b \end{pmatrix}
\end{equation}
on the two coordinates $i,j$, with other entries zero. At the double zero use the chosen ratio $u/v$ in place of $b/a$. If the products of hinges on the sampled radii and the entries of $B_{pq}$ are continuous on a compact parameter set, their integrals can be matched exactly by a finite sum with nonnegative weights. Indeed, after normalization their joint integral belongs to the compact convex hull of the evaluation vectors, by the finite-dimensional convex hull theorem. Multiply the finite convex combination by the original mass and discard zero terms. Hence \eqref{gram} is preserved. One may do this for each ray pair separately.

\subsection{The curvature term}

Fix one pair and suppress the subscripts on $F$. It is smooth near $(0,0)$ because squared distance is smooth there. Along $x=0$ both $F$ and $F_x$ vanish, the latter by first variation. Along $y=0$ the analogous identities hold. Consequently, with $m(s,t)=F_{xxyy}(s,t)$, for $0\le x,y\le R$,
\begin{equation}\label{integral}
             F(x,y)=\int_0^R\!\int_0^R
              (x-s)_+(y-t)_+\,m(s,t)\,ds\,dt .
\end{equation}
The normal-coordinate expansion \cite[(9)]{Pennec} gives
\begin{align}
 F(x,y)&=-\tfrac13K_{ij}(1-G_{ij}^2)x^2y^2+O((x+y)^5),\label{quartic}\\
 m(s,t)&=m_0+O(R),\qquad
 m_0=-\tfrac43K_{ij}(1-G_{ij}^2) .\label{density}
\end{align}
The quartic Taylor coefficient determines $m(0,0)$, and smoothness bounds the change of $m$ on the rectangle. In particular $m_0$ is the same for all signs on a given pair of axes. Strict negative curvature on that plane gives $m>0$ for all small $R$.

\subsection{A short proof for fixed samples}

Here is a discrete proof of the first assertion of Theorem~\ref{radial}. Divide distances by $r$. On the fixed positive samples $0<x_1<\cdots<x_n$ of one ray take the hinge functions with knots
\[
                       x_1/3,\quad x_1,\quad \ldots,\quad x_{n-1}.
\]
Their evaluation matrix is triangular with positive diagonal. The coefficients interpolating $x^2$ are all positive. The first is $3x_1/2$, the second when present is $x_1+x_2-3x_1/2$, and subsequent coefficients are $x_j-x_{j-2}$ for $3\le j\le n$. These are the successive increases in slope of the piecewise linear interpolant starting at the first knot with value zero.

Take the tensor product of the two evaluation matrices for each nonempty pair. By \eqref{quartic} the normalized excess is
\[
       r^{-2}F(rx,ry)=\tfrac14m_0r^2x^2y^2+O(r^3).
\]
Inverting the fixed matrices gives strictly positive coefficients of order $r^2$ for small $r$. All knot ratios are fixed and positive. Thus $M=O(r^2)$ in \eqref{gram}, and $G$ is positive definite by independence. Apply Lemma~\ref{hinge}, rescale and use Proposition~\ref{prices}. The positive first knots matter because a single tripod cannot have just one of its two thresholds zero.

\section{Uniform control of the radii}

\begin{lemma}[Keeping both knots away from zero]\label{annularlemma}
Suppose $m_0>0$ in \eqref{density}. For small $R$ and any $0<\epsilon\le R$, the excess $F$ on $[\epsilon,R]^2$ is a positive integral of hinge products with knots in $[\epsilon/4,R]^2$. The matrix contribution \eqref{matrix} integrated against this measure has both diagonal entries
\begin{equation}\label{cost}
 \frac{m_0+O(R)}8(R^2-\epsilon^2)\log(R/\epsilon)+O(R^2)
\end{equation}
and off-diagonal entries $O(R^2)$, uniformly in $\epsilon$.
\end{lemma}
\begin{proof}
In \eqref{integral} retain $s,t\ge\epsilon$ unchanged. On $0\le s<\epsilon$ replace $s$ by $s_-=\epsilon/4$ and $s_+=3\epsilon/4$ with respective weights
\[
 \ell_-(s)=\frac{3\epsilon/4-s}{\epsilon/2},\qquad
 \ell_+(s)=1-\ell_-(s).
\]
The replacement is exact because $(x-s)_+$ is affine in $s$ on this interval for every $x\ge\epsilon$. Do the same in $t$ using product weights when both coordinates are small.

The individual weights may be signed. Each has absolute value at most $3/2$ and integral $\epsilon/2$ over $[0,\epsilon]$. Thus for fixed $t\ge\epsilon$ each resulting density on a vertical line is $m_0\epsilon/2+O(R\epsilon)$, with the same estimate for a horizontal line. Each of the four corner masses is $m_0\epsilon^2/4+O(R\epsilon^2)$. All are positive for small $R$, uniformly in $\epsilon$. The total mass stays $O(R^2)$.

On the unchanged square, integrating $t/(4s)$ or $s/(4t)$ gives the leading term in \eqref{cost} by \eqref{density}. On the lines the density is $O(\epsilon)$, the length at most $R$, and either ratio at most $4R/\epsilon$. The corner ratios are bounded by three. These contributions are $O(R^2)$, and the off-diagonal bound follows from the total mass.
\end{proof}

\begin{proof}[Proof of the uniform assertion of Theorem~\ref{radial}]
Apply Lemma~\ref{annularlemma} to each signed pair on distinct axes. There are only finitely many pairs. The total matrix has norm at most $C R^2(1+\log(R/\epsilon))$, for a constant independent of the samples. In \eqref{annulus} choose $c_0$ small enough to keep this below the least eigenvalue of $G$. The finite convex combination argument following Lemma~\ref{hinge} gives a finite product for the exact samples. Proposition~\ref{prices} gives the spectral assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{free}]
In each nonempty pair choose the order so that the second ray has just one mark, of radius $0<y\le R$. For this pair the squared distance to the fixed mark, minus $x^2$, is convex in $x$ by the $\cat$ inequality \cite[II.1]{BH}. Thus $F_{xx}\ge0$. From the two vanishing conditions at $y=0$ and boundedness of $m$,
\[
        0\le F_{xx}(s,y)=\int_0^y (y-t)m(s,t)\,dt\le C y^2 .
\]
This argument allows $m$ to change sign. Use
\[
 b(s)=\frac{sy}{2R},\qquad
 F(x,y)=\int_0^R (x-s)_+(y-b(s))_+
                   \frac{F_{xx}(s,y)}{y-b(s)}\,ds .
\]
Here $y-b(s)\ge y/2$, so the measure has mass at most $2CRy$. The ratio $b(s)/s=y/(2R)$ is constant, including its chosen value at zero. The two diagonal contributions in \eqref{matrix} are therefore $O(y^2)$ and $O(R^2)$, uniformly even as $y\downarrow0$. As before the total matrix is dominated by $G$ for small $R$. The parameter interval is compact, the matrix is continuous with the indicated value at zero, and finite convex combinations finish the proof by Lemma~\ref{hinge} and Proposition~\ref{prices}.
\end{proof}

The same proofs allow a mixture of the hypotheses. On a Hadamard manifold it suffices to have negative sectional curvature on pairs of axes which both carry more than one mark on some signed ray, with \eqref{annulus} required only on those pairs. A pair with identically zero excess needs no tripod.

\section{The limiting range for two rays}\label{tworays}

Write $z=\cos\theta$ and $m_0=4(-K)(1-z^2)/3$. In this section both rays have positive sign. For $0<\epsilon<R$ put
\[
   D(x,y)=\dd(\gamma_1(x),\gamma_2(y))^2,\qquad
   q_R(a,b)=1-2(1-a/R)(1-b/R).
\]

\begin{lemma}[A necessary matrix inequality]\label{necessary}
If $\mathcal P(\epsilon,R)$ holds, then
\begin{equation}\label{required}
 \begin{pmatrix}1&z_R\\ z_R&1\end{pmatrix}
 \succeq \frac14\int_\epsilon^R\!\int_\epsilon^R
 \begin{pmatrix}
 b/a & q_R(a,b)\\ q_R(a,b) & a/b
 \end{pmatrix}
 m(a,b)\,da\,db,\qquad
 z_R=1-\frac{D(R,R)}{2R^2}.
\end{equation}
\end{lemma}
\begin{proof}
Take successively finer grids in $[\epsilon,R]$ on both rays, including the endpoints, with mesh tending to zero. Embed each finite grid with the centre in a product as in $\mathcal P$. All marks of each ray lie on the geodesic from the centre to its radius-$R$ endpoint by equality in the triangle inequality and uniqueness of geodesics. Interpolate along these two geodesics at unit speed. The resulting squared cross distances $D_n$ converge uniformly to $D$ on $[\epsilon,R]^2$, since they agree on the grids and distances before squaring are bounded by $2R$ and are $1$-Lipschitz in each variable.

In each factor the projections have constant speeds $u,v\ge0$. Write $d_j$ for the distance of the two projected endpoints at radius $R$. The comparison matrix of the projected triangle is
\[
       C_j=\begin{pmatrix}
          u^2&(u^2+v^2-d_j^2/R^2)/2\\
          (u^2+v^2-d_j^2/R^2)/2&v^2
       \end{pmatrix}\succeq0
\]
by the triangle inequality. Summing $C_j$ gives the left side of \eqref{required}, independently of $n$.

Euclidean factors contribute quadratics to $D_n$. In a real tree let $h$ be the length of the common initial segment of the projections. If $uv>0$ and $0<h<\min(uR,vR)$, put $a=h/u,\ b=h/v$. The contribution is
\[
               (ux-vy)^2+4uv(x-a)_+(y-b)_+ .
\]
In all other cases it is quadratic, including opposite initial directions and nested segments. Thus the distributional derivative $\partial_x^2\partial_y^2D_n$ on $(\epsilon,R)^2$ is a positive measure $\mu_n$, with mass $4uv$ at each interior pair of thresholds, added with multiplicity. This follows by twice differentiating each hinge in its own variable. For such a factor
\[
                 C_j=uv
                 \begin{pmatrix}b/a&q_R(a,b)\\ q_R(a,b)&a/b\end{pmatrix}.
\]
Indeed $d_j=uR+vR-2h$. In particular, the off-diagonal here is the comparison inner product at $R$ and need not be $uv$.

For any smooth compactly supported $0\le\chi\le1$ in the open square the matrix sum dominates the right side of \eqref{required} with $\chi\,d\mu_n$ in place of $m\,da\,db$. Uniform convergence gives distributional convergence $\mu_n\to m\,da\,db$ by integration against the fourth derivatives of test functions. This applies entrywise after multiplying the smooth matrix by $\chi$. Pass to the limit and then let the cutoffs tend to one. The ratios are bounded for fixed $\epsilon>0$, giving \eqref{required}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sharp}]
Fix $A>0$ and take $\epsilon=R\exp(-A/R^2)$. The matrix in Lemma~\ref{annularlemma} tends to $(m_0 A/8)I_2$. If $m_0 A/8<1-|z|$, it is dominated by the two-ray Gram matrix for small $R$. Lemma~\ref{hinge} therefore gives $\mathcal P(\epsilon,R)$.

Conversely, the right side of \eqref{required} has the same limit, since $|q_R|\le1$ and both diagonal integrals have the leading term of \eqref{cost}. The left side tends to the Gram matrix because $z_R=z+O(R^2)$ by \eqref{quartic}. If $m_0 A/8>1-|z|$, the inequality fails for all sufficiently small $R$. Failure persists on enlarging the radial interval. The limit of $L(R)$ is consequently $8(1-|z|)/m_0$, as claimed.
\end{proof}

The argument uses arbitrarily fine finite grids, allowing a different product at each step. It therefore yields finite obstructions without assuming the two whole ray segments embed in one product.

\subsection{Finite subsets and integrals of trees}

Thurston \cite{Thurston} asked whether every finite subset of a $\cat$ space embeds isometrically in a finite product of metric trees, and whether an entire $\cat$ space embeds in a measurable integral of real trees. Monod's answer there discusses projections of geodesics in products. Lebedeva and Petrunin \cite{LP} prove a six-point comparison for products of trees. Theorem~\ref{sharp} gives finite counterexamples to the first question already on two short rays in the real hyperbolic plane. Theorem~\ref{zeroplane} below gives a seven-point counterexample on a smooth Hadamard surface.

The same finite examples exclude measurable integrals and even approximation by tree products. Indeed for $n$ marks the set of squared tree distance vectors normalized by $\sum_{i<j}d_{ij}^2=1$ is compact. Span the marks by their finite subtree, attach the marks as leaves of length zero if needed, then suppress unmarked vertices of degree two. Only finitely many tree types remain, each with bounded edge lengths, and zero lengths are allowed in the limit. The normalized squared distance vectors of finite products are exactly the convex hull of this compact set, as scaling a tree by $\sqrt{\lambda}$ gives weight $\lambda$. The convex hull is compact in finite dimension. If squared distances are integrals of squared tree distances, weight the measure by the sum of the squared distances in the fibre and normalize to a probability, ignoring zero fibres. The normalized vector is a barycentre in that same compact convex hull.

It follows that a smooth Riemannian manifold is flat if and only if every point has a neighbourhood all of whose finite subsets embed isometrically in finite products of trees. A negatively curved plane is ruled out by Theorem~\ref{sharp}. At a positively curved plane use orthogonal unit vectors $u,v$ and mark the centre and the three points $\exp_o(\pm ru),\exp_o(rv)$. The sum of squared distances from the third point to the first two is $4r^2-2Kr^4/3+O(r^5)$ by \eqref{quartic}, violating the midpoint inequality for small $r$. Conversely a flat manifold has convex Euclidean neighbourhoods.

\section{What can be achieved by gluing at points}\label{local}

Let $\G$ consist of spaces obtained from Euclidean convex pieces, including points and segments, by finitely many one-point gluings. Distances across a junction add. Their positive-diameter finite subsets are spectral by the Euclidean theorem \cite[Theorem~1.1]{OAI} and the point-gluing theorem \cite[Theorem~10.1]{Gren}. For this use, at each gluing one need only retain finitely many sites in each piece, including its junctions. Coincident labels can be grouped.

Each member of $\G$ is a tree of pieces. More explicitly, we may complete each Euclidean convex piece and keep all existing junctions. This enlarges the space isometrically and ensures the $\cat$ property by the gluing theorem \cite[II.11]{BH}. Make a node for each piece and for each distinct junction, connecting junctions to their incident pieces. This is a tree by induction. At a gluing point insert a new junction node if needed and identify the two junction nodes. A geodesic follows the unique route in this tree and is straight within each piece. A triangle which is isometric, including its interior, to a nondegenerate Euclidean triangle lies in one piece. Otherwise removing a separating junction would disconnect the triangle. Two such triangles with a common segment of positive length therefore lie in the same piece.

\begin{lemma}\label{closed}
For fixed $n$, the set of distance tables of $n$ marks in members of $\G$ is closed, allowing coincident marks.
\end{lemma}
\begin{proof}
Keep only the smallest subtree of the incidence tree connecting the marks. For this description attach each mark as a leaf to its piece or to its junction. Suppress unmarked degree-two nodes. A piece traversed at just two locations contributes the segment between them, and a junction has zero length. Equivalently, keep the branching nodes and replace every intervening chain by one interval of its total length. A retained piece records the Euclidean positions of the incident ports, one per branch, including ports carrying marks. At a retained junction these positions coincide.

There are at most $n-2$ branching nodes for $n\ge2$ and only finitely many such tree types. Along a convergent sequence choose one type. Every interval length and every within-piece port distance is bounded by the diameter of the marks, by taking leaves in the corresponding two branches. After translating one port to zero we can place each finite port set in $\R^n$. Take a common convergent subsequence of coordinates and interval lengths. Glue the limiting pieces according to the tree, identifying endpoints of zero length intervals. Distances between marks are sums along the tree and hence converge to the prescribed entries.
\end{proof}

\subsection{A Euclidean core and terminal segments}

For Euclidean locations $z_i$ and terminal lengths $b_i\ge0$ the positive-diameter table
\begin{equation}\label{wire}
 d_{ij}=\|z_i-z_j\|+b_i+b_j\qquad(i\ne j)
\end{equation}
is spectral over every field. For completeness we give a separate proof for wire prices by singleton interpolation, also discussed in \cite[\S2.4]{Ald}. Start with the Euclidean spectral point \cite[Theorem 1.1]{OAI} at scale $c$ on a nonconstant core. If locations coincide, first group their factors at each distinct site. Pulling back along this grouping preserves direct sums up to unused zero blocks. Work first over an infinite field. On the complete graph the tuple of individual wires is exactly $(T_{G,\mathbf 1+\delta_e})_{e\in E}$, and no vertex is isolated. By \cite[Theorem 12.23]{WZ} the tuple of logarithms of wire values can be interpolated toward the tuple of the flattening at a single vertex $i$. This last log tuple is one on edges incident to $i$ and zero elsewhere. Give the old tuple weight $c/(c+b_i)$ and use the new scale $c+b_i$. This adds $b_i$ to exactly the incident distances. Iterate. For a constant core start at the first positive terminal with its flattening. The extension theorem \cite[Theorem 4.16]{WZ} applies to the generated subsemiring with its induced order. For a finite field perform interpolation over its algebraic closure and precompose the resulting point with scalar extension. Only wire coordinates are interpolated. No convexity for arbitrary cuts is used.

For instance take a right cross in real hyperbolic space of curvature $-1$ with all radii $r$. Each side has length $L=\arcosh(\cosh^2 r)$ by the cosine law. Since $\sqrt2 r<L<2r$, set
\[
 b=\frac{L-\sqrt2r}{2-\sqrt2}.
\]
Use a Euclidean cross of radius $r-b$ and add $b$ at each tip. The new sides have length $\sqrt2(r-b)+2b=L$. The radii and diagonals are correct. This works in any dimension with any number of mutually orthogonal axes.

\begin{theorem}[A small cross at a negative plane]\label{localresult}
Let $u,v$ be unit vectors at a point $o$ of a smooth Hadamard manifold. Suppose their angle $\theta$ belongs to $(0,\pi)$ and their sectional curvature $K$ is strictly negative. For every sufficiently small $r>0$ the distances on
\[
 o,\quad A_i=\exp_o(ir u),\quad B_j=\exp_o(jr v),\qquad i,j\in\{-1,1\}
\]
are of the form \eqref{wire} and hence spectral over every field.
\end{theorem}
\begin{proof}
Divide all distances by $r$. Write $a=2\sin(\theta/2)$, $b=2\cos(\theta/2)$, $\ell_+=a$, $\ell_-=b$, and $C_0=-K\sin^2\theta/6>0$. Equation~\eqref{quartic} gives
\begin{equation}\label{expand}
 \dd(A_i,B_j)/r=\ell_{ij}+(C_0/\ell_{ij})r^2+O(r^3),
\end{equation}
where the subscript $ij$ denotes the sign product. Indeed the quartic correction before taking the square root is $-Kr^4\sin^2\theta/3$. The quotient extends smoothly at zero by first dividing the smooth squared distance by $r^2$ and taking the positive root.

Use two planar axes meeting at angle $\theta+w$. Give their tips terminal lengths $x_i=t+i p$ and $y_j=t+j q$ in normalized units. Take core radii $1-x_i$ and $1-y_j$. Radii and opposite distances are then automatic. The four remaining outputs are
\[
 U_{ij}=x_i+y_j+
 \sqrt{(1-x_i)^2+(1-y_j)^2-2ij(1-x_i)(1-y_j)\cos(\theta+w)} .
\]
For the inverse function theorem first allow signed parameters near zero. With $\alpha=1-a/2$, $\beta=1-b/2$, the derivative at zero is
\[
 (\dd U)_{ij}=
 \begin{cases}
 \alpha(2t+i(p+q))+(b/2)w,&j=i,\\
 \beta(2t+i(p-q))-(a/2)w,&j=-i .
 \end{cases}
\]
The two within-class differences recover $p+q,p-q$. The two averages on $(t,w)$ have determinant $-a\alpha-b\beta<0$. Thus an exact smooth local inverse exists. Inserting \eqref{expand} gives $p,q=O(r^3)$ and
\[
 t=\frac{C_0}{a\alpha+b\beta}r^2+O(r^3)
\]
by taking $a$ times the first average plus $b$ times the second. The inverse has a quadratic remainder in the perturbation of the output, of order $O(r^4)$. The four terminal fractions therefore lie in $(0,1)$ for sufficiently small $r$. Multiply all lengths by $r$ to conclude.
\end{proof}

\subsection{Two extra marks}\label{limits}

\begin{lemma}[Initial directions]\label{initial}
Consider a centre with finitely many pairs of opposite marks, all at radius $r$, such that all distances between different axes are strictly below $2r$. Assume at least two axes. In any realization in $\G$, the arms start in a common piece. For a pair of axes let $z$ be the cosine of their positive initial directions. The cross distances are
\[
 f_{ijz}(s_i,t_j),\qquad
 f_c(s,t)=s+t+\sqrt{(r-s)^2+(r-t)^2-2c(r-s)(r-t)}
\]
for terminal lengths in $[0,r)$ and signs $i,j$. Here $|z|<1$. If a marked arm can be extended beyond its tip by a prescribed mark with strict triangle inequality through the tip to some other axis, the terminal length of this arm is zero.
\end{lemma}
\begin{proof}
The tree of pieces gives each arm a positive initial segment in one piece. Arms in different initial pieces have distance $2r$ through the centre. The graph joining different axes is connected. All initial segments therefore share a piece. Opposite directions in it are antipodal since opposite tips are $2r$ apart. Parallel axes would give an antipodal cross pair. Project each tip to the end of its initial segment in the common piece. The projections are distinct, so the route between tips passes through both projections. The cosine law gives the formula. If the terminal length is positive, the route from any continuation back to another axis must pass through the tip, contrary to strictness.
\end{proof}

For $|c|<1$, $f_c$ increases strictly in each variable below $r$. Its derivative in $s$ is one minus
\[
 \frac{r-s-c(r-t)}{\sqrt{(r-s-c(r-t))^2+(1-c^2)(r-t)^2}} .
\]
In particular, in unit-radius coordinates both derivatives are bounded below by a positive constant on $[0,1/2]^2$ for $c$ in any fixed compact subinterval of $(-1,1)$.

\begin{theorem}[Two extensions]\label{seven}
For the cross of Theorem~\ref{localresult} add the two marks $\exp_o(2ru)$ and $\exp_o(2rv)$. For sufficiently small $r$ the seven marks are spectral over every field and admit no realization in $\G$, even as a limit. In constant negative curvature the obstruction to $\G$ holds for every $r>0$.
\end{theorem}
\begin{proof}
Theorem~\ref{radial} applies with the two positive radius sets $\{1,2\}$ and negative sets $\{1\}$. For point gluing, noncollinearity in a Hadamard manifold gives the strict inequalities in Lemma~\ref{initial}. Both positive tips must therefore have zero terminal lengths. Write $z$ for the cosine of the positive directions in the common piece. In constant negative curvature the negative pair and positive pair have the same distance, so strict monotonicity forces both remaining terminal lengths to vanish. A Euclidean cross has the sum of squares of one same-sign and one mixed-sign distance equal to $4r^2$. Strict hyperbolic comparison makes this sum larger.

In variable curvature use the notation $a,b,C_0$ from \eqref{expand}. The positive pair forces
\[
 r^2(2-2z)=r^2(a^2+2C_0r^2+O(r^3)),\qquad
                        z=\cos\theta-C_0r^2+O(r^3).
\]
The negative pair differs from $f_z(0,0)$ by $O(r^4)$. In normalized units $z$ stays in a compact subset of $(-1,1)$, so the derivative bound following Lemma~\ref{initial} applies, with a constant depending on $\theta$. Monotonicity first rules out either terminal fraction reaching $1/2$, then bounds their sum by $O(r^3)$. Thus a mixed pair has squared distance
\[
       r^2(2+2z)+O(r^5)=b^2r^2-2C_0r^4+O(r^5).
\]
Equation~\eqref{expand} gives the opposite sign of the quartic correction. This contradicts $C_0>0$. Lemma~\ref{closed} excludes limits as well.
\end{proof}

In particular, a smooth finite-dimensional Hadamard manifold is flat exactly when every table of at most seven of its points can be realized in a member of $\G$. Indeed a nonflat one has a negative sectional plane, and a complete simply connected flat manifold is Euclidean.

\subsection{Several axes sharing a common piece}

\begin{theorem}[Frame test]\label{frame}
For an orthonormal $m$-frame at $o$ in a smooth Hadamard manifold, $m\ge3$, mark $o$ and $\exp_o(\pm r e_i)$ for each axis. If these tables occur in $\G$ along a sequence $r\downarrow0$, then
\begin{equation}\label{add}
 k_{ij}:=-K_o(e_i,e_j)=w_i+w_j\quad(i\ne j),\qquad w_i\ge0 .
\end{equation}
For three axes the strict triangle inequalities on the three $k_{ij}$ suffice for realization for all sufficiently small $r$ provided the distances for each pair of axes are unchanged under flipping either sign separately.
\end{theorem}
\begin{proof}
At each radius use Lemma~\ref{initial}. Denote terminal lengths by $s_i^\sigma$, positive-direction cosines by $z_{ij}$, and cross distances by $d_{ij}^{\sigma\tau}$. We have
\[
 r\sqrt{2-2\sigma\tau z_{ij}}\le d_{ij}^{\sigma\tau}
 =\sqrt2r+\frac{k_{ij}}{6\sqrt2}r^3+O(r^4).
\]
Taking both signs yields $|z_{ij}|=O(r^2)$. The derivative bound as in Theorem~\ref{seven} now gives $s_i^\sigma=O(r^3)$. With $\alpha=1-1/\sqrt2$, the expansion of the formula in Lemma~\ref{initial} is
\[
 d_{ij}^{\sigma\tau}=\sqrt2 r+\alpha(s_i^\sigma+s_j^\tau)
              -r\sigma\tau z_{ij}/\sqrt2+O(r^5).
\]
Average over both signs. The cosine term cancels. The bounded nonnegative numbers
$w_i(r)=3(\sqrt2-1)(s_i^++s_i^-)/r^3$ satisfy $k_{ij}=w_i(r)+w_j(r)+O(r)$. Take one convergent subsequence for all axes.

For the converse use three orthogonal directions in a common three-dimensional core and opposite arms with equal terminal fractions $x_i$. At unit radius the map to the three distances $f_0(x_i,x_j)$ has invertible derivative $\alpha(x_i+x_j)_{i<j}$ at zero. Its local inverse gives
\[
 x_i=\frac{w_i}{6(\sqrt2-1)}r^2+O(r^3),\qquad
 w_i=(k_{ij}+k_{i\ell}-k_{j\ell})/2>0
\]
for distinct $i,j,\ell$. All fractions are admissible for small $r$.
\end{proof}

For example, take a unit vector $e_1$ in the complex hyperbolic plane, $e_2=Je_1$ and $e_3$ orthogonal to their complex line. In the normalization of \cite[p.~5]{Kap}, the three curvature magnitudes are $4,1,1$. They violate \eqref{add}. The whole frame is spectral at small radii by Theorem~\ref{free}. Each pair alone is covered by Theorem~\ref{localresult}.

\section{One longer side and the structure of its factors}\label{crosses}

For $\sqrt2\le d\le2$, write $\cross d$ for the five-point table
\[
 OA=OB=OC=OD=1,\quad AC=BD=2,\quad
 AD=BC=CD=\sqrt2,\quad AB=d.
\]
Here $AB$ denotes distance, and similarly for the other pairs. A five-point calculation illustrates the effect of a single shifted tripod.

\paragraph{A consequence of the product theorem.}
Take a tree rooted at $o$ with a negative ray and a positive ray that forks at distance $h\in[0,1]$ from the root. Let $a,b$ be the points at distance one on the two positive branches and $c$ the point at distance one on the negative ray. In the product of this tree and a line take
\[
 O=(o,0),\quad A=(a,1),\quad B=(b,-1),\quad
 C=(c,-1),\quad D=(c,1).
\]
Scale by $1/\sqrt2$. The radii are one. The opposite pairs have length two, $AD=BC=CD=\sqrt2$, and
\[
 AB^2=2+2(1-h)^2 .
\]
The geometric tree here is a subset of a tripod with its vertex at the fork. Thus Proposition~\ref{prices} gives every $\cross d$ over every field. In the notation $D_k=\sup\{d:\cross d\text{ is spectral over } k\}$, this is $D_k=2$. The upper bound is just the triangle inequality.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.92,thick]
\draw[teal!80!black] (-2,0)--(0,0)--(.8,0)--(1.76,.72)
  (.8,0)--(1.76,-.72);
\foreach \x/\y in {-2/0,0/0,.8/0,1.76/.72,1.76/-.72}
  \fill (\x,\y) circle(1.6pt);
\node[left] at (-2,0) {$c$};
\node[above] at (0,0) {$o$};
\node[above] at (-1,0) {$1$};
\node[below] at (.4,0) {$h$};
\node[right] at (1.76,.72) {$a$};
\node[right] at (1.76,-.72) {$b$};
\node[above left] at (1.4,.45) {$1-h$};
\node at (3.1,0) {$\times$};
\draw[teal!80!black] (4,0)--(8,0);
\foreach \x/\y/\z in {4/{-1}/{B,C},6/0/O,8/1/{A,D}}{
  \fill (\x,0) circle(1.6pt);
  \node[below] at (\x,0) {$\y$};
  \node[above] at (\x,0) {$\z$};}
\end{tikzpicture}
\caption{The two factor coordinates before rescaling. Both $C$ and $D$ project to $c$ in the tree. Moving the fork changes only $AB$.}
\end{figure}

\begin{proposition}[Where the excess occurs]\label{prod}
For $d>\sqrt2$, $\cross d$ is not a limit of tables in $\G$. In any finite product of members of $\G$ realizing $\cross d$, only factors with nonzero projected radii and nested segments $OC,OD$ can contribute to $AB^2-CD^2$. Their contribution is given by \eqref{branch}.
\end{proposition}
\begin{proof}
In any $\cat$ realization the triangle $ACD$ is flat. Its Euclidean comparison triangle has median length one from $D$ to $AC$, equal to $OD$. Along $AC$ the squared comparison distance to $D$ minus the squared actual distance is nonnegative and concave by the $\cat$ inequality. It vanishes at the midpoint and hence throughout the segment. In particular the one-sided derivative of distance to $D$ at $A$ agrees with its Euclidean value. By first variation the angle at $A$ equals its comparison angle, so the flat triangle lemma gives the entire filled triangle \cite[II.2--3]{BH}. The midpoint of $BD$ gives a flat triangle $BCD$ in the same way. In a single member of $\G$ these nondegenerate triangles share $CD$ and therefore lie in one piece. The common midpoint gives $AB=CD$. Lemma~\ref{closed} rules out approximation as well.

To identify the necessary branching, consider any realization in a finite product. In each factor $j$ the projection of $O$ is still the common midpoint, since product geodesics consist of factor geodesics with common parameter. Omit the index temporarily and write $u=OA=OC$, $v=OB=OD$ for factor distances. The midpoint inequalities give
\[
 AD^2+CD^2\ge2(u^2+v^2),\qquad BC^2+CD^2\ge2(u^2+v^2).
\]
Both hold with equality in the product, hence in every factor. If $u v=0$, then $AB=CD$. Otherwise, if $|u-v|<CD<u+v$, the two median equalities give nondegenerate flat triangles by the same argument. The common piece argument gives $AB=CD$. When $CD=u+v$, the equalities force $AD=BC=|u-v|$. The shorter of $OA,OD$ is contained in the longer, and likewise for $OB,OC$. Thus $AB=u+v$.

It remains to consider the factors $J$ where $u,v>0$ and $CD=|u-v|$. Here $OC,OD$ are nested. Put $h=(u+v-AB)/2$, so $0\le h\le\min(u,v)$. In a tree this is the common initial length of $OA,OB$. In a general piece two continuations may enter a new flat at a junction at an arbitrary angle, so we use only the distance formula. A positive excess here means the two continuations of the same incoming geodesic are not nested. Restoring indices gives
\begin{equation}\label{branch}
 d^2-2=\sum_j\big(\dd(A_j,B_j)^2-\dd(C_j,D_j)^2\big)
       =4\sum_{j\in J}(u_j-h_j)(v_j-h_j),
\end{equation}
where the subscript denotes projection to a factor.
\end{proof}

\begin{corollary}[Rigidity at the endpoint]\label{rigid}
For $d=2$, discard constant factors. In every remaining factor $u=v$. Exactly half the total squared radius is in factors with $C=D$ and immediate branching of $OA,OB$. The other half is in line configurations with $A=D$ and $B=C$.
\end{corollary}
\begin{proof}
The equalities above imply $AD^2=BC^2$ in each factor. On $J$, $AD=u+v$ and $CD=|u-v|$. Thus
\[
 2=d^2-2\le4\sum_J uv\le\sum_J(u+v)^2
   =\sum_J AD^2\le2.
\]
Equality forces $h=0$ and $u=v$ on $J$. Off $J$ it forces $AD=BC=0$, again giving $u=v$. Summing $AD^2$ on $J$ gives the split.
\end{proof}

\subsection{Smooth and analytic realizations}

No $\cross d$ with $d>\sqrt2$ embeds in a real analytic Hadamard manifold. In such a manifold the squared distance is real analytic by the analytic inverse function theorem for the exponential map, including on the diagonal. Write the coordinate geodesics through $O$ as $\gamma,\eta$, with $\gamma(1)=A$ and $\eta(1)=B$. The flat triangle $ACD$ contains the right triangle $OCD$ with perpendicular sides at $O$, so
$\dd(\gamma(s),\eta(t))^2=s^2+t^2$ for small negative $s,t$. Analytic continuation in the two parameters proves this identity everywhere. We give a smooth counterexample to this rigidity below.

\paragraph{A smooth surface with just one longer side.}
Choose a smooth nonnegative bump $\chi$ supported inside $(0,\pi/2)$, positive somewhere and extended periodically. In polar coordinates on the plane use
\[
 g=dr^2+J^2d\vartheta^2,\qquad
 J=r+\chi(\vartheta)\int_0^r(r-s)e^{-1/s^2}\,ds .
\]
The correction to the Euclidean metric is $(J^2-r^2)(x\,dy-y\,dx)^2/r^4$. It extends with all derivatives zero at the origin because the integral vanishes to infinite order. The metric dominates the Euclidean metric, so closed bounded balls are compact. The curvature is $-J_{rr}/J\le0$ off the origin and zero at it. The four coordinate rays at radius $r$ give opposite distances $2r$ and three chords of Euclidean length $\sqrt2 r$. For the fourth, equality would force a minimizing curve to be the straight Euclidean chord. Its angular speed is nonzero where the metric increases, a contradiction. The broken path via the centre is not geodesic, so the distance is strictly below $2r$. The normalized fourth side tends to $\sqrt2$ as $r$ decreases to zero. After normalization these crosses are all spectral by Proposition~\ref{prices}, while Proposition~\ref{prod} excludes them from $\G$ at every radius.

\section{A flat centre with a finite obstruction}\label{flatcentre}

The negative curvature hypothesis in Theorem~\ref{radial} cannot simply be dropped for the product embedding. Even fixed radial patterns can fail. This is a different seven-point test from Theorem~\ref{seven}.

\begin{theorem}[A shrinking pattern outside tree products]\label{zeroplane}
There is a smooth Hadamard surface, flat to infinite order at $o$, with two perpendicular rays and a sequence $\rho_n\downarrow0$ for which the following holds. The centre and the three marks at radii $\rho_n,2\rho_n,3\rho_n$ on each ray admit no isometric embedding in a finite Euclidean product of real trees and Euclidean spaces, for all sufficiently large $n$.
\end{theorem}
\begin{proof}
On the two rays use the grid $x,y\in\{1,2,3\}$. For squared cross distances $D$ set
\[
        \mathcal L(D)=\sum_{i,j=1}^3 c_i c_j D(i,j),
               \qquad (c_1,c_2,c_3)=(1,-2,1).
\]
In any such product with the centre marked, $\mathcal L(D)\ge0$. Indeed the projections of the three marks on each ray are equally spaced on the geodesic to the last mark. As in Lemma~\ref{necessary}, each factor contributes a quadratic, possibly plus a positive multiple of a product of two hinges. The functional kills every quadratic in $x,y$ of total degree at most two. Its value on a hinge product is the product of two nonnegative second differences.

\smallskip\noindent\emph{A single patch of curvature.}
Let $B(s,\vartheta)\ge0$ be smooth, supported near the polar coordinates of $(1,1)$ in the first quadrant with $1<s<2$, normalized by $\int B\,ds\,d\vartheta=1$. Extend it periodically in the angle and put
\[
 U(r,\vartheta)=\int_0^r(r-s)B(s,\vartheta)\,ds,\qquad
 g_\eta=dr^2+\big(r+\eta U(r,\vartheta)\big)^2d\vartheta^2 .
\]
For $\eta\ge0$ this gives a smooth complete metric on the plane of curvature $-\eta B/(r+\eta U)\le0$ off the origin. It is Euclidean near the origin and dominates the Euclidean metric. The coordinate rays remain unit-speed geodesics.

Let $D_\eta(x,y)$ be squared distance between $(x,0)$ and $(0,y)$ in Cartesian coordinates. At $\eta=0$ the minimizing segment is $((1-t)x,ty)$, $0\le t\le1$. The first variation of energy for fixed endpoints gives
\[
 \left.\frac{d}{d\eta}\right|_{0}D_\eta(x,y)
   =\int_0^1 2r U(r,\vartheta)\dot\vartheta^2\,dt .
\]
Indeed the geodesic depends smoothly on the parameter near the Euclidean segment by the inverse function theorem for the exponential map, and its path variation has zero first derivative of energy at fixed metric. Along the segment $r^2\dot\vartheta=xy$ and $xy/r=y\cos\vartheta+x\sin\vartheta$. Substituting and changing variable to $\vartheta$ gives
\begin{equation}\label{patch}
       D'_0(x,y)=2\int
       (xy-ay-bx)_+ B(s,\vartheta)\,ds\,d\vartheta,
       \qquad (a,b)=s(\cos\vartheta,\sin\vartheta).
\end{equation}
At $a=b=1$ the array inside the integral, without the factor two, is
\[
             \begin{pmatrix}0&0&0\\0&0&1\\0&1&3\end{pmatrix},
        \qquad \mathcal L=3-2-2=-1 .
\]
For $|a-1|,|b-1|<1/128$ the change of this second difference is at most $\sum_{i,j}|c_i c_j|(i+j)/128=1/2$ by the Lipschitz bound for the positive part. Choose the support there so that $\mathcal L(D'_0)<0$. As $\mathcal L(D_0)=0$, there is a constant $c>0$ with
$\mathcal L(D_\eta)=-c\eta+o(\eta)$.

\smallskip\noindent\emph{One surface for all scales.}
Take $\rho_n=10^{-n}$ and $\eta_n=\exp(-1/\rho_n)$ for $n\ge1$. On the plane set
\[
        g=dr^2+J^2d\vartheta^2,\qquad
        J=r+\sum_{n\ge1}\rho_n\eta_n U(r/\rho_n,\vartheta).
\]
The function $U$ vanishes for $r\le1$ and is affine in $r$ for $r\ge2$. On $\rho_n\le r\le10\rho_n$ every derivative $\partial_r^j\partial_\vartheta^\ell(J-r)$ is $O_{j,\ell}(\eta_n\rho_n^{1-j})$. Indeed the terms with index below $n$ vanish, the $n$th term obeys this bound by rescaling, and all later terms are affine with total slope and angular derivatives of the slope bounded by $O_\ell(\sum_{k>n}\eta_k)$. These bounds decay faster than every power of $r$. Passing to Cartesian coordinates as in the preceding section gives a smooth metric agreeing to all orders with the Euclidean one at the origin. Since $J_{rr}\ge0$ and $J\ge r$, the surface is Hadamard.

Rescale radii by $\rho_n$ and distances by $1/\rho_n$. On the ball of rescaled radius three, larger patches are absent. The angular coefficient $J(\rho_n r,\vartheta)/\rho_n$ differs from $r+\eta_n U(r,\vartheta)$ by at most $C r\sum_{k>n}\eta_k=o(\eta_n)r$. Both balls are geodesically convex, since distance from the centre is the radial coordinate and both metrics are Hadamard. The comparison of angular coefficients therefore compares all distances in the ball within a factor $1+o(\eta_n)$. The rescaled squared distance array differs from $D_{\eta_n}$ entrywise by $o(\eta_n)$. Its value under $\mathcal L$ is negative for large $n$, as required.
\end{proof}

\section{Analytic metrics at zero-curvature planes}\label{analytic}

For fixed samples the obstruction in Theorem~\ref{zeroplane} disappears in the analytic category. The relevant order of vanishing can be different on different planes.

\begin{theorem}[Analytic Hadamard manifolds]\label{analyticmain}
For a real analytic Hadamard manifold the fixed-pattern assertion of Theorem~\ref{radial} holds for every linearly independent family of directions, allowing zero sectional curvature on any of their planes.
\end{theorem}
\begin{proof}
In normal coordinates at $o$ write the pullback metric as $g_z=I+A_z$, where $I$ is the Euclidean tangent metric. The form $A_z$ is positive semidefinite. Indeed convexity of geodesic distance gives
$\dd(\exp_o(tz),\exp_o(tz'))\le t\,\dd(\exp_o(z),\exp_o(z'))$ for $0<t<1$. Dividing by $t$ and taking the limit shows that $\exp_o$ does not decrease distances, hence the differential does not decrease norms. The Gauss lemma gives $A_z(z,w)=0$.

\smallskip\noindent\emph{The first nonzero planar term.}
Fix a signed pair of unit directions $U,V$ and let $\Pi$ be their plane. Restrict both the base point and the arguments of $A$ to $\Pi$. If this restriction vanishes near zero, small chords in this plane have exactly their Euclidean lengths by the preceding distance lower bound. Otherwise analyticity gives a first nonzero homogeneous term of degree $N\ge2$ in the base point. In orthonormal coordinates on $\Pi$ it has the form
\begin{equation}\label{jet}
     A_{\rho z}(w,w)=\rho^N Q(z)\det(z,w)^2+O(\rho^{N+1}),
                  \qquad z,w\in\Pi ,
\end{equation}
where $Q$ is a nonzero nonnegative homogeneous polynomial of degree $d=N-2$. In fact the leading symmetric matrix $P(z)$ kills $z$. The equations $P(z)z=0$ imply that $P_{12}$ is divisible by $z_1z_2$, and writing $P_{12}=-z_1z_2 Q$ gives $P_{11}=z_2^2 Q$, $P_{22}=z_1^2 Q$. Positivity follows by taking the limit of $\rho^{-N}A_{\rho z}$.

\smallskip\noindent\emph{Comparing a chord with the ambient geodesic.}
For fixed $x,y>0$ let $\ell(t)=(1-t)xU+tyV$ with velocity $w$. In the scaled metric $I+A_{\rho z}$ let $\ell+h$ be the minimizing geodesic with the same endpoints, parametrized at constant speed for $0\le t\le1$. Both paths stay in a fixed bounded set by comparison with the chord. The Euclidean energy of $\ell+h$ is $|w|^2+\|\dot h\|_2^2$. Positivity and the chord energy from \eqref{jet} give
\[
                 \|h\|_\infty\le\|\dot h\|_2=O(\rho^{N/2}).
\]
We must allow $h$ to leave $\Pi$. Set $a_\rho(z,v)=\sqrt{A_{\rho z}(v,v)}$. As a seminorm in $v$ it is bounded by $C\rho|v|$ on bounded sets by the normal-coordinate estimate $A_z=O(|z|^2)$. For fixed $w$, the function $a_\rho(\cdot,w)$ is also $O(\rho)$-Lipschitz there. To see this let $f(z)=A_{\rho z}(w,w)\ge0$. Both the gradient and Hessian of $f$ are bounded by $M=C\rho^2$ on a ball with one unit to spare. Taylor's inequality at $z-\nabla f(z)/M$ gives $|\nabla f|^2\le2Mf$. Apply this to bound the gradient of $\sqrt{f+\delta}$ and let $\delta\downarrow0$.

These two Lipschitz estimates give
\[
 \|a_\rho(\ell+h,w+\dot h)-a_\rho(\ell,w)\|_2
              \le C\rho(\|h\|_\infty+\|\dot h\|_2)=O(\rho^{N/2+1}).
\]
Since $\|a_\rho(\ell,w)\|_2=O(\rho^{N/2})$, the two $A$-energies differ by $O(\rho^{N+1})$. The Euclidean energy is minimized by the chord, and the full energy by the geodesic. These bounds yield
\begin{align}
 \rho^{-2}F_{pq}(\rho x,\rho y)
      &=\rho^N H(x,y)+O(\rho^{N+1}),\label{ambient}\\
 H(x,y)&=\sin^2\theta\, x^2y^2
           \int_0^1 Q\big((1-t)xU+tyV\big)\,dt,\nonumber
\end{align}
where $\theta$ is the angle between $U,V$. Here $\det(\ell,w)^2=x^2y^2\sin^2\theta$.

\smallskip\noindent\emph{Positivity of the mixed derivative.}
Substitute $s=ty/((1-t)x)$ in \eqref{ambient}. By homogeneity,
\[
 H(x,y)=\sin^2\theta\,xy
       \int_0^\infty Q(U+sV)(1/x+s/y)^{-N}\,ds .
\]
Twice differentiating $x f(1/x)$ gives $x^{-3} f''(1/x)$. Applying this identity in both variables gives
\[
 H_{xxyy}(x,y)=\frac{\sin^2\theta\,N(N+1)(N+2)(N+3)}{x^3y^3}
     \int_0^\infty \frac{s^2 Q(U+sV)}{(1/x+s/y)^{N+4}}\,ds>0 .
\]
Differentiation under the integral is valid locally for $x,y>0$ since $Q$ has degree $N-2$ and the integrands and required derivatives are $O(s^{-2})$ at infinity. The polynomial $Q$ cannot vanish on the whole open sector.

\smallskip\noindent\emph{Interpolation on a fixed grid.}
For a positive sample $x_1<\cdots<x_n$ first use knots $x_0=0,x_1,\ldots,x_{n-1}$. As $s$ runs from $0$ to $x_n$, the vector $((x_i-s)_+)_{i=1}^n$ is piecewise affine between its values at successive knots, ending at the zero vector. Its coefficients in the knot basis are therefore nonnegative, each positive on some open interval. The same holds for the other ray. The polynomial $H$ is divisible by $x^2y^2$, so \eqref{integral} applies to $H$ with density $H_{xxyy}$. Integrating products of the coefficients shows that every coefficient of $H$ in the product basis is strictly positive. Perturb the first knot on each ray slightly to the right. Invertibility and coefficient positivity persist by continuity.

For this fixed pair of grids \eqref{ambient} now gives positive coefficients of order $\rho^N$ for the normalized excess. The ratios of all knots are fixed. Summing over the finitely many pairs gives $M=o(1)$ in \eqref{gram}, so Lemma~\ref{hinge} and Proposition~\ref{prices} apply.
\end{proof}

The proof uses analyticity only to ensure that each planar restriction of $A$ either vanishes locally or has finite order at zero. This weaker hypothesis suffices for the same conclusion in the smooth Hadamard case.

\section{Further questions}

Theorem~\ref{sharp} separates two problems for a pair of negatively curved rays. The first asks how far one can extend a common product construction towards the centre. The second asks for compatible prices on both entire short segments. A solution of the second problem by an isometric embedding into products of real trees and Euclidean spaces, even one finite sample at a time, is ruled out by Theorem~\ref{sharp}. Other spectral constructions might reach the centre.

The mixed derivative also gives a local test beyond negative sectional planes. Any open rectangle on which $F_{xxyy}<0$ contains a finite grid that, together with the centre, fails the tree-product test. Indeed the nonnegative measures in the proof of Lemma~\ref{necessary} could not converge to a negative density there. At a plane with $K=0$, can one characterize the metrics for which every fixed radial pattern admits a product realization after shrinking? By Theorem~\ref{analyticmain} it remains to understand restrictions that vanish to infinite order without vanishing locally.

\paragraph{Research methods.}
OpenAI Codex was used to develop the arguments, search the literature, prepare this manuscript and write computational checks. Claude Fable 5.2 reviewed an earlier version of the five-point arguments. The checks concern finite identities and examples. The tensor price theorems cited here are external inputs.

\end{document}